\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,graphicx,fancyhdr}
\usepackage[hidelinks,pdftitle={Mode selection and the stability of alternating two-cycles in repulsive self-attention}]{hyperref}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}

\newcommand{\half}{\tfrac12}
\newcommand{\astar}{a_{\mathrm c}}
\newcommand{\kk}{k_{\mathrm m}}

\newcommand{\calL}{\mathcal L}
\newcommand{\peak}{a_{\mathrm{lock}}}
\newcommand{\eps}{\varepsilon}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}

\begin{document}
\begin{center}
{\LARGE\bfseries Mode selection and the stability of alternating\\[4pt]
two-cycles in repulsive self-attention\par}
\medskip
{\small 27 December 2026}
\end{center}

\begin{abstract}
When repulsive attention destabilizes a regular polygon, do adjacent tokens move in opposite directions? In the condensed scaling of Gao, Yang and Chen, we prove that the maximizing wave number reaches the alternating mode at a unique scaled sharpness $\astar\simeq2.1636521743$. At this transition the dispersion maximum is quartic. We compute the finite-polygon correction and prove that the alternating two-cycle is supercritical. Just below the transition its small-amplitude portion is unstable. In the infinite lattice the critical gap amplitude is $0.261967\ldots\,(\astar-a)+O((\astar-a)^2)$. Here the limit is taken from below. The coefficient includes coupling to long waves and cannot be read off from the alternating orbit alone. For even polygons we obtain a discrete version of this law. For localized perturbations of the stable lattice orbit we prove nonlinear decay and identify the leading Gaussian profile.
\end{abstract}
\section{Why the first flip matters}
A repulsive attention layer moves each token away from a weighted average of its neighbours. On a circle, a regular polygon balances these forces. A small change in one gap can upset the balance. The closer neighbour receives more weight, the token overshoots, and the preferred neighbour can switch at the next step. This raises two questions. Which spatial pattern first reverses sign at each step? When does the resulting motion attract nearby configurations?

The interacting-particle view of attention has led to precise results on clustering and metastability \cite{GLPR,GKPR}. We study a different regime of this framework, the discrete repulsive layer with a masked diagonal. Gao, Yang and Chen \cite{GYC} obtained the finite Fourier multipliers, a lattice limit and a formula for the first flip in terms of a maximization. They also studied two-step Floquet multipliers and gave exact cluster orbits, including a relative orbit with coincident tokens in Appendix~E. Our cycle keeps all tokens distinct and returns each labelled token after two steps. Their formula leaves the maximizer implicit. Their numerical phase diagram concerns trajectories from specified preparations, whereas our results concern a particular orbit and its local stability.

Two features make this problem tractable. A logarithmic derivative of the Jacobi product orders the extrema of the response. Along the alternating orbit a half-period shift reduces a two-step stability calculation to a real quadratic test. The interaction between these arguments is important. At the critical sharpness the alternating mode has a fourth-order loss in wave number, while the common rotation has a second-order loss. Both enter the leading stability boundary.

We give the exact model and results in Sections~2--3. Sections~4--8 prove the mode selection and stability laws. Section~9 treats nonlinear relaxation on the infinite lattice. Section~10 gives reproducible estimates and checks.
\clearpage
\section{The circle map and its lattice limit}
Write $h=2\pi/N$, $b=\sqrt{2}\beta$, $a=bh^2$ and $t=(1-\gamma)/\gamma$. In the notation of \cite{GYC}, $a=4\pi^2\chi$. We keep $a>0$ fixed as $N$ grows and work with $t>1$. The tokens are complex numbers $z_j=\exp(\ii h(j+x_j))$ of modulus one, with indices modulo $N$. The layer is
\begin{equation}\label{layer}
 z_j^+=\frac{t z_j-\sum_{l\ne j}p_{jl}z_l}{|t z_j-\sum_{l\ne j}p_{jl}z_l|},
 \qquad
 p_{jl}=\frac{\exp(b\,\mathrm{Re}(\bar z_j z_l))}
 {\sum_{s\ne j}\exp(b\,\mathrm{Re}(\bar z_j z_s))}\quad(l\ne j).
\end{equation}
We measure displacement in units of one polygon edge in angle. Put
\[
 d_m=m+x_{j+m}-x_j,\quad
 W_h(d)=\exp\!\left(\frac{a}{h^2}(\cos(hd)-1)\right).
\]
The decrement $G_{h,j}$ in $x_j^+=x_j-G_{h,j}(x)$ is
\begin{equation}\label{decr}
 G_{h,j}=\frac1h\arctan
 \frac{\sum_m W_h(d_m)\sin(hd_m)}
 {\sum_m W_h(d_m)(t-\cos(hd_m))}.
\end{equation}
Here and below finite sums use $0<|m|\le N/2$, with weight $1/2$ at the two endpoints when $N$ is even. This counts a single antipodal token. The real part of the local update is positive, which fixes the angle branch.

For $h=0$ the indices run over $\Z$, $m\ne0$, $W_0(d)=\exp(-ad^2/2)$, and
\begin{equation}\label{lattice}
 G_{0,j}(x)=\frac{\sum_m d_m W_0(d_m)}{(t-1)\sum_m W_0(d_m)}.
\end{equation}
This is the lattice model in \cite[eqs.~(144)--(145)]{GYC} after rescaling the displacement. The polygon is $x=0$. A constant shift of $x$ is a rotation and has no effect on the decrement.

\begin{center}
\includegraphics[width=.97\linewidth]{spectrum.pdf}
\end{center}
{\small\noindent\textbf{Figure 1.} Left, the limiting maximizer $\kk/(2\pi)$, extended to $a=0$ by continuity. Right, $1000(\rho-1)$ for the exact two-step Jacobian of \eqref{layer} after deleting one rotation multiplier. The gap amplitude $u$ is defined in \eqref{orbit}. Curves at the two sizes almost coincide on the right of the panel. Section~10 describes the computations.\par}
\clearpage
\section{Main results}
Let $\E_h$ denote expectation on offsets $m$ with probabilities proportional to $W_h(m)$, before displacing any tokens. Define
\begin{equation}\label{symb}
 A_h=\E_h\cos(hm),\qquad
 L_h(k)=\E_h\!\left[\left(\cos(hm)-a\frac{\sin^2(hm)}{h^2}\right)
                  (\cos(mk)-1)\right].
\end{equation}
At zero mesh use $A_0=1$ and $\sin(hm)/h=m$. Differentiating \eqref{decr} gives the multiplier $1-L_h(k)/(t-A_h)$, as in \cite[eqs.~(58)--(66), (152)--(154)]{GYC}. The admissible $k$ in $[0,\pi]$ are multiples of $h$ for the polygon and all wave numbers for the lattice. Thus a positive response reaches a multiplier of $-1$ at $t=A_h+L_h(k)/2$.

\begin{thm}[Selection of the first mode]\label{selection}
For $a>0$ the response $L_0$ is positive on $(0,\pi]$ and has exactly one maximum there. Put $v_m=\exp(-a(m^2-1)/2)$ and
\begin{equation}\label{rdef}
 R(a)=\sum_{m\ge1}(-1)^{m-1}m^2(1-am^2)v_m .
\end{equation}
There is a unique zero $\astar$ of $R$ on $(0,\infty)$, with $2.1636521743<\astar<2.1636521744$. For $a<\astar$ the response increases and then decreases, with a nondegenerate interior maximum at $\kk$. For $a\ge\astar$ it increases up to $\kk=\pi$. The maximum is quartic at equality and quadratic above. As $a\uparrow\astar$,
\[
 (\pi-\kk)^2=\frac{P}{2Q}(\astar-a)+O((\astar-a)^2).
\]
For large even $N$ the transition to $k=\pi$ near $\astar$ occurs at
\[
 \peak(h)=\astar+(\eta-Q/P)h^2+O(h^4),\qquad
 -0.02654<\eta-Q/P<-0.02653.
\]
At the transition the only other maximizing wave number in $[0,\pi]$ is $\pi-h$.
\end{thm}

To specify the nonlinear result, let $N$ be even or take the lattice. In one phase the even tokens lie ahead of their polygon sites and the odd tokens lie behind. The next phase exchanges their roles. In gap units this reads
\begin{equation}\label{orbit}
 x_j(n)=(-1)^{n+j}u/2,\qquad 0<u<1 .
\end{equation}
Adjacent gaps alternate between $1-u$ and $1+u$. In \eqref{decr} for the even row at phase zero, put $d_m=m-u\one_{\{m\ \mathrm{odd}\}}$. Solving $G_{h,0}=u$ gives
\begin{equation}\label{branch}
 t=t_h(u)=\frac{\sum_m W_h(d_m)\sin(h(d_m+u))}
                 {\sin(hu)\sum_m W_h(d_m)} .
\end{equation}
Use the continuous limit in $h$ or $u$ at zero. Reflection makes the other row exact as well. We only use the formula locally, where $t_h>1$ and $hu<\pi/2$.
\clearpage
\subsection*{Stability and its meaning}
The two-step derivative has a neutral multiplier at zero wave number. We call a cycle strictly stable in the spectral sense if every other multiplier lies inside the unit disk and the neutral branch decreases quadratically away from zero in the lattice case. For finite polygons the rotation is factored out. We call a cycle unstable when some multiplier has modulus greater than one.

\begin{thm}[Stability boundary]\label{stability}
For each fixed $a\ge\astar$ and all sufficiently small $u>0$, the orbit \eqref{orbit} is strictly stable on the lattice and on every sufficiently large even polygon. The upper bound on $u$ can be chosen independently of $N$. The branch is supercritical,
\[
 t_h(u)=A_h+\ell_h-c_h u^2+O(u^4),\qquad
 \ell_h=L_h(\pi)/2,\qquad c_h>0 .
\]
These expansions and the sign of $c_h$ persist near $\astar$.

For $|a-\astar|$, $h$, and $u>0$ sufficiently small there is a threshold $U_h(a)\ge0$. The orbit is strictly stable for $u>U_h(a)$ and unstable for $0<u<U_h(a)$. At a positive threshold there is an extra unit multiplier. In the lattice,
\begin{equation}\label{slope}
 U_0(a)=\frac{P}{2\sqrt{QH}}(\astar-a)_+
      +O((\astar-a)^2),\qquad
 0.26195<\frac{P}{2\sqrt{QH}}<0.26198 .
\end{equation}
For bounded real $s$ and $a=\astar-sh^2$, the finite-size law is
\begin{equation}\label{discrete}
 \frac{U_h(a)^2}{h^4}
 =\frac1H\max_{j=1,2,\ldots}
 \big[P(s+\eta)j^2-Qj^4\big]_+ +O(h^2).
\end{equation}
Here $[x]_+=\max(x,0)$. Locally $U_h(a)=0$ precisely when $a\ge\peak(h)$ for the even polygon, and when $a\ge\astar$ for the lattice.
\end{thm}

The constants $P,Q,\eta$ are defined in \eqref{pq} and \eqref{eta}, and $H$ in \eqref{coupling}. The term involving $H$ records feedback from slowly varying rotations. A scalar calculation on the alternating family gives the wrong coefficient in \eqref{slope}. For a finite polygon strict stability implies local exponential attraction up to a constant rotation. Indeed, project each iterate onto mean-zero displacements by subtracting its mean. The projected two-step derivative has spectral radius below one, so some power contracts locally. The removed increments are summable.

In the normalization of \cite{GYC} the limiting crossover is at $\chi_{\rm c}=\astar/(4\pi^2)\simeq0.054806$. At this value the polygon first flips at $\gamma=1/(2+\ell)\simeq0.320211$. Sharpness selects a mode, whereas feedback moves the system through the flip.

The result is local. It gives no basin size uniform in $N$, no classification of other attractors, and no prediction for random initializations far from the regular polygon. In particular we do not infer a boundary for chaos from a Floquet multiplier.

\clearpage
\section{A single maximum from the Jacobi product}
Write $x=\cos k$, $T_m(\cos k)=\cos(mk)$ and
\[
 \Theta(x,a)=1+2\sum_{m\ge1}\ee^{-am^2/2}T_m(x),\qquad
 F=(1+2a\partial_a)\Theta .
\]
Then $L_0(k)=(F(x,a)-F(1,a))/(\Theta(1,a)-1)$. The following derivative test is the key to locating the maximum.

\begin{lem}\label{ratio}
On $[-1,1]$, $\Theta_x>0$ and $\partial_x(F_x/\Theta_x)<0$.
\end{lem}
\begin{proof}
The Jacobi product \cite[eq.~20.5.3]{DLMF} with argument $k/2$ and nome $\exp(-a/2)$ has linear factors in $x$ proportional to $x+b_n$, with $b_n=\cosh((n-\half)a)$, $n\ge1$. Set $r_n=(x+b_n)^{-1}$ and $S_i=\sum_{n\ge1}r_n^i$. Then
\[
 \Theta_x=\Theta S_1,\qquad
 \partial_x\log\Theta_x=S_1-S_2/S_1 .
\]
The product is positive. The derivative of the last expression with respect to $b_j$ is
\[
 -r_j^2\left[(1-r_j/S_1)^2+\frac{S_2-r_j^2}{S_1^2}\right]<0 .
\]
Each $b'_j(a)>0$. Thus $\partial_x(F_x/\Theta_x)=2a\partial_a\partial_x\log\Theta_x<0$. All differentiations converge locally uniformly for $a>0$ by exponential decay.
\end{proof}

We need $F(-1)>F(1)$. For $a\ge1$ this follows by retaining the odd terms of the difference, all nonnegative and some positive. For $a<1$, Gaussian Fourier transformation and periodization give
\begin{equation}\label{poisson}
 F(\cos k,a)=\sqrt{2\pi/a}\sum_{n\in\Z} g((k-2\pi n)/\sqrt a),
 \qquad g(y)=y^2\ee^{-y^2/2}.
\end{equation}
Indeed the Fourier coefficients before applying $1+2a\partial_a$ are $\ee^{-am^2/2}$. Pair the distances $(2j-1)\pi$ at $k=\pi$ with $2j\pi$ at $k=0$, $j\ge1$. The central summand at zero vanishes and $g$ is decreasing beyond $\sqrt 2$. This proves the claim. In particular $F_x(1)<0$ by Lemma~\ref{ratio}.

Now $F_x(-1)=2\ee^{-a/2}R(a)$. For $a\le2$ the second $k$-derivative of \eqref{poisson} at $\pi$ is positive because $g''(y)=(y^4-5y^2+2)\ee^{-y^2/2}$ and $y^2\ge\pi^2/2>(5+\sqrt{17})/2$. For $a\ge2$ the first term of $R'$ is $-1$, the second is negative, and the absolute tail is bounded by
\[
 \sum_{m\ge3}(m^4+m^6)\ee^{-(m^2-1)}<0.28 .
\]
Here $a\ee^{-a(m^2-1)/2}$ decreases for $a\ge2$ and successive majorants have ratio below $0.006$. Thus $R$ decreases to $-\infty$ in this range.
\clearpage
\section{The finite shift of the first flip}
The signs and Lemma~\ref{ratio} prove uniqueness and positivity in Theorem~\ref{selection}. At a stationary point in $x$, $F_{xx}<0$. At the transition $x=-1$ this yields a negative fourth derivative in $k$. Also \eqref{poisson} gives $\kk/\sqrt a\to\sqrt2$ as $a\downarrow0$, since the noncentral terms are uniformly negligible on $[0,\pi]$ and $g$ has a strict positive maximum on the positive half-line away from both ends.

Put $\ell=L_0(\pi)/2$ and $Z=\sum_{m\ge1}v_m$. In the following three constants evaluate all expressions at $a=\astar$:
\begin{gather}
 P=-\frac{R'(\astar)}{2\ell Z},
 Q=\frac{\sum_{m\ge1}(-1)^{m-1}m^4(1-am^2)v_m}{24\ell Z},
 \label{pq}\\
 \eta=-\frac{1}{R'(\astar)}
  \sum_{m\ge1}(-1)^{m-1}m^2 v_m
  \left[\frac{am^4(1-am^2)}{24}-\frac{m^2}2+\frac{am^4}3\right].
 \label{eta}
\end{gather}
The signs just proved give $P,Q>0$. For $y=k^2$, $\Delta=a-\astar$, set
\begin{equation}\label{edge}
 B_h(y,a)=\frac{L_h(\pi)-L_h(\pi-k)}{\ell_h}.
\end{equation}
Expansion at the edge gives
\begin{equation}\label{tay}
 B_h(y,a)=P(\Delta-\eta h^2)y+Q y^2
          +O\big(y(|\Delta|+h^2+y)^2\big).
\end{equation}
Indeed the coefficient of $y$ at $h=0$ is $-R(a)/(2\ell Z)$. For $h>0$, the factor $W_h(m)$ changes by a relative $am^4h^2/24$ to first order in $h^2$, and the factor multiplying $\cos(mk)-1$ inside \eqref{symb} changes by $h^2(-m^2/2+am^4/3)$. Derivatives of the normalization contribute nothing to the $h^2 y$ term since $R(\astar)=0$.

\paragraph{Control of the expansions.}
For $|hm|\le\pi$, $W_h(m)\le\exp(-2am^2/\pi^2)$. This bound with a smaller positive decay constant still holds up to a constant factor for bounded small shifts of $m$. Along $0\le h'\le h$, derivatives in $h'^2$ of $(\cos(h'd)-1)/h'^2$ and $\sin(h'd)/h'$ grow at most polynomially in $|d|$, by their power series on bounded $h'd$. The same holds for any fixed number of displacement or $a$ derivatives of these factors. Taylor remainders in the weighted sums are therefore summable with any fixed polynomial moment. The omitted tails of the zero-mesh sums are exponentially small in $1/h^2$. This justifies \eqref{tay}, also after Taylor expansion of the derivatives used below. For derivatives in $\cos k$ one can use $\|T_m^{(r)}\|_\infty\le m^{2r}$ by the polynomial Markov inequality. In particular $L_h\to L_0$ in any fixed such norm.
\clearpage
\subsection*{Sampling the edge}
At $h=0$ the minimizer of \eqref{edge} for $\Delta<0$ near zero solves $\partial_y B_0=0$ with $\partial_{yy}B_0=2Q+o(1)$. This gives the stated square-root approach of $\kk$ to $\pi$. Compactness separates the other wave numbers from the maximum outside any fixed neighbourhood of the edge. Inside a small neighbourhood $B_h$ is strictly convex in $y$ and vanishes at zero. Hence $B_h(y,a)/y$ increases for $y>0$. Its sign at the first available $y=h^2$ determines whether the edge wins. At that point
\[
 B_h(h^2,a)/h^2=P\Delta+(Q-P\eta)h^2+O((|\Delta|+h^2)^2)
\]
has positive $a$-derivative near $\astar$. This proves the expansion for $\peak$ and the tie assertion. The numerical signs are enclosed in Section~10.

For every fixed $a>0$, $L_h$ stays positive off zero for all sufficiently small meshes. Near zero this uses $F_x(1)<0$, and elsewhere it follows by compactness. For fixed $a>\astar$, strict monotonicity in $\cos k$ also persists, including at both endpoints. The first flip on a large even polygon then occurs at $t=A_h+\ell_h$. These arguments complete Theorem~\ref{selection}.

\section{The alternating family}
Write $\E=\E_0$, let $\E_o$ and $\E_e$ mean expectation with the odd or even indicator inserted, without renormalizing, and put $X=am^2$. The lattice response of the even row before division by $t-1$ is
\[
 f(u)=\frac{\sum_m d_m W_0(d_m)}{\sum_m W_0(d_m)},\qquad
 d_m=m-u\one_{\{m\ {\rm odd}\}} .
\]
Since $W'_0(d)=-ad W_0(d)$, Taylor expansion gives
\begin{equation}\label{cubic}
 f(u)=\ell u-cu^3+O(u^5),\quad
 \ell=\E_o(X-1),\quad
 c=\frac a6\big[3\ell^2-\E_o(3-6X+X^2)\big].
\end{equation}
In fact the denominator relative to its value at zero is $1+a\ell u^2/2+O(u^4)$, and the normalized numerator has cubic coefficient $a\E_o(3-6X+X^2)/6$. Thus $t_0(u)=1+f(u)/u$. Formula \eqref{branch} is even in $u$ and smooth at zero by oddness of its numerator. At finite mesh its constant term is $A_h+\ell_h$ by linearization, and $c_h=c+O(h^2)$ by the summable bounds above.

The reduced one-step map for signed gap amplitude $v$ is $v\mapsto v-2G_{h,0}(v;t)$, where the row is evaluated on the alternating pattern. Its derivative at $v=u$ with $t=t_h(u)$ held fixed is
\begin{equation}\label{zd}
 -1+z_h u^2+O(u^4),\qquad z_h=4c/\ell+O(h^2).
\end{equation}
For clarity, each row moves by the decrement, while the gap changes by twice that amount. On the lattice the derivative is
\[
 1-2u\frac{f'(u)}{f(u)}
 =1-2\frac{\ell-3cu^2+O(u^4)}{\ell-cu^2+O(u^4)}
 =-1+\frac{4c}{\ell}u^2+O(u^4).
\]
Smooth convergence gives the finite-mesh coefficient.

\clearpage
\subsection*{Three signs}
In addition to $c$, the sideband calculation uses the moments
\begin{equation}\label{mom}
 T_o=\E_o[X(3-X+\ell)],\qquad T_e=\ell\,\E_e X,\qquad
 D=\frac{\E[(X-1)m^2]}{2\ell}.
\end{equation}

\begin{lem}\label{signs}
For $a\ge2$ we have $\ell,c,D>0$ and $T_o>T_e\ge0$.
\end{lem}
\begin{proof}
Let $V=\sum_{m\ge2}v_m$, so $Z=1+V$. The following bounds leave slack to make all estimates uniform,
\[
 V<0.051,\qquad \sum_{m\ge3}m^4 v_m<0.028,\qquad
 \sum_{m\ge2}m^2v_m<0.203 .
\]
They follow at $a=2$ by taking the terms $m=2,3$ as applicable and bounding the tail from $4$ by its first term times $1.01$. They decrease with $a$ and their versions multiplied by $a$ are at most twice the displayed bounds. In particular
\[
 (a-1)/1.051\le\ell\le a-1+0.028a/9<a,\qquad D>0 .
\]
For $2\le a\le4$, $3-6a+a^2<0$. The remaining odd terms in the expectation in \eqref{cubic} are bounded above by $0.028a^2$, whereas $3\ell^2>0.66a^2$. For $a\ge4$ the respective bounds on the whole expectation and $3\ell^2$ are $1.028a^2$ from above and $1.5a^2$ from below. This proves $c>0$. Finally
\[
 \frac{ZT_o}{a}\ge 2-(a-1)V-a\sum_{m\ge3}m^4v_m>1.84,
 \qquad \frac{ZT_e}{a}\le a\sum_{m\ge2}m^2v_m<0.406 .
\]
\end{proof}

\section{Two coupled Fourier modes}
Use $k\in[-\pi/2,\pi/2)$ and, for the polygon, $k\in h\Z$. In the ordered basis
$\ee^{\ii kj},\,(-1)^j\ee^{\ii kj}$, the one-step derivative at the positive phase and the sign matrix are
\[
 M(k,u)=\begin{pmatrix}A&\ii B\\ \ii C&E\end{pmatrix},
 \qquad S=\operatorname{diag}(1,-1).
\]
Here $A,B,C,E$ are real, with $h,a$ suppressed. Indeed the positive and negative rows are reflections of each other. To see the entries explicitly, let $p_m(u)$ be the derivative of the even-row decrement \eqref{decr} in the independent distance $d_m$ at the orbit, holding $t$ fixed. The odd-row coefficients are $p_{-m}(u)=p_m(-u)$. For the half-weighted endpoints use the corresponding half derivatives. Substitution of the two waves gives
\[
 A=1-\sum_m p_m(u)(\cos(mk)-1),\quad
 C=-\sum_m p_m(u)\sin(mk),\quad
 E=A(k+\pi,u),\quad B=C(k+\pi,u).
\]
\clearpage
Changing the sign of $u$ conjugates $M$ by $S$. It follows that the two-step derivative is $K^2$ where
\begin{equation}\label{K}
 K=SM=\begin{pmatrix}A&\ii B\\-\ii C&-E\end{pmatrix}.
\end{equation}
Thus we only have to put the two eigenvalues of $K$ in the open unit disk. At $u=0$ they are $1-L_h(k)/\ell_h$ and $-1+L_h(k+\pi)/\ell_h$. In particular the two are both $+1$ at $k=0$. A test that follows only the second eigenvalue at this double point can lose a leading term.

\begin{lem}[The local determinant]\label{det}
Put $y=k^2$, $w=u^2$. Near $k=u=0$ and $a\ge\astar$ fixed, or near $\astar$ on either side, the function
\[
 J_h(y,w,a)=\frac{\det(I-K)}{1-A}
           =1+E-\frac{BC}{1-A}
\]
extends smoothly across $y=0$ and satisfies
\begin{equation}\label{coupling}
 J_h(y,0,a)=B_h(y,a),\qquad
 \partial_w J_0(0,0,a)=H(a):=\frac{4c}{\ell}
                  +\frac{T_o^2-T_e^2}{\ell^2 D}>0 .
\end{equation}
For $0<|k|$ sufficiently small, strict stability of this block is equivalent to $J_h>0$. If $J_h<0$ the block is unstable.
\end{lem}
\begin{proof}
At zero mesh with $g_1(d)=dW_0(d)$ the distance derivative is
\[
 p_m(u)=\frac{g_1'(d_m)+af(u)g_1(d_m)}
 {(t_0(u)-1)\sum_j W_0(d_j)} .
\]
At $u=0$ the derivative in $u$ of its numerator is
$amW_0(m)[(3-am^2)\one_{\{m\ {\rm odd}\}}+\ell]$. The denominator is even in $u$. Hence with remainders uniform for $a$ in small compact neighbourhoods,
\begin{align*}
 1-A&=y\{D+O(y+w+h^2)\},\\
 C&=-ku\{(T_e+T_o)/\ell+O(y+w+h^2)\},\\
 B&=-ku\{(T_e-T_o)/\ell+O(y+w+h^2)\},\\
 1+E&=B_h(y,a)+w\{4c/\ell+O(y+w+h^2)\}.
\end{align*}
The last line uses \eqref{zd}. The smooth factors follow from parity and Gaussian summability. All angular series extend analytically to a fixed strip in $k$, and local analyticity in $u$ follows from uniformly nonzero denominators near the real base point. Thus division by $y$ introduces no singularity. This proves \eqref{coupling}.

The real characteristic polynomial of $K$ has both roots inside the unit disk precisely when $\det(I-K),\det(I+K),1-\det K$ are positive. This follows by pairing conjugate roots or testing the real roots at $\pm1$. Here $\det(I+K)$ is near four. It remains to check the third inequality.
\clearpage
We have the exact identity
\[
 1-\det K=(1-A)+(1+E)-\det(I-K) .
\]
At $\astar$ the linear part in $(y,w)$ at zero mesh is $Dy+(4c/\ell)w$ by \eqref{tay}. Both coefficients remain positive for small changes of $a$ and $h$. At any fixed $a>\astar$, $B_0$ has strictly positive $y$-derivative at zero, which only increases the first coefficient. The remainders are uniformly quadratic in $y,w$ after taking the linear part at the given parameters. Thus $1-\det K>0$ except at $y=w=0$. Since $1-A>0$ for $y>0$, the sign of $J_h$ decides the test. A negative sign forces a real eigenvalue above one. At equality one eigenvalue equals one and the other is strictly inside. \end{proof}

\section{The stability boundary}
At $k=0$ the rotation multiplier is one, and the second multiplier of $K$ lies strictly inside by \eqref{zd} for sufficiently small $u>0$. Outside a small fixed interval about $k=0$ in the reduced zone, Theorem~\ref{selection} gives strict stability at $(a,h,u)=(\astar,0,0)$, with a uniform margin by compactness. This persists nearby. The same reasoning applies at every fixed $a>\astar$.

Write $H=H(\astar)$ and $r=|\Delta|+h^2$. Equations \eqref{tay} and \eqref{coupling} imply
\begin{equation}\label{normal}
 J_h=P(\Delta-\eta h^2)y+Qy^2+Hw+
 O\big(y(r+y)^2+w(r+y+w)\big).
\end{equation}
The derivative in $w$ exceeds $H/2$ on a sufficiently small box. At $w=0$ the sign is exactly that of the original response difference. For each allowed $y>0$ in this box define $W_h^*(y,a)$ to be zero if $B_h(y,a)\ge0$. Otherwise let it be the unique positive root in $w$ of $J_h=0$. Indeed negativity requires $y=O(r)$, and the root then exists and is $O(r^2)$ by the derivative bound. Setting $W_h^*(0,a)=0$ gives a continuous function on the local interval. Consequently
\begin{equation}\label{threshold}
 U_h(a)^2=\max_{y\ {\rm allowed}} W_h^*(y,a)
\end{equation}
is the claimed threshold, with the maximum taken locally. This proves the exact condition for $U_h=0$ by Section~5. In particular, the strict sign of the finite correction matters at $a=\astar$. For fixed $a>\astar$ one uses $J_h(y,0,a)>0$ off zero and $\partial_w J_h>0$ locally.

When $h=0$ and $\Delta<0$, \eqref{normal} yields the maximum of $[P|\Delta|y-Qy^2]_+/H$ up to $O(|\Delta|^3)$ in squared amplitude. The parabola peaks at $y=P|\Delta|/(2Q)$, proving \eqref{slope}. When $\Delta=-sh^2$ only bounded $j$ can contribute at $y=j^2h^2$. Substitution gives \eqref{discrete}, uniformly on bounded $s$-intervals, including ties. This proves Theorem~\ref{stability}.

\clearpage
\section{Nonlinear diffusion of localized errors}
The lack of a spectral gap at small wave number prevents a direct contraction argument on $\Z$. Here the map depends on differences of displacements. This gives two differences in the nonlinear remainder and makes it summable in time. Related Gaussian relaxation mechanisms for periodic waves in parabolic equations appear in \cite{JZ,SSSU}. We give the discrete argument for \eqref{lattice}.

\begin{thm}[Diffusion on the lattice]\label{diffusion}
Fix a strictly stable small cycle from Theorem~\ref{stability} at $h=0$. Let $v(n)$ be the error from its positive phase after $2n$ steps. If $\|v(0)\|_{\ell^1(\Z)}=\eps$ is sufficiently small, then for $\nabla v_j=v_{j+1}-v_j$,
\begin{equation}\label{decay}
 \|v(n)\|_\infty\le C\eps(1+n)^{-1/2},\qquad
 \|\nabla v(n)\|_2\le C\eps(1+n)^{-3/4}.
\end{equation}
In cells $V_r=(v_{2r},v_{2r+1})^\top$ there are $\mathcal M\in\R$ and $\nu>0$ with
\begin{equation}\label{gaussian}
 V_r(n)=\mathcal M\binom11
 \frac{\exp(-r^2/(4\nu n))}{\sqrt{4\pi\nu n}}+o(n^{-1/2})
\end{equation}
uniformly in $r$. For fixed $a\ge\astar$,
\[
 \lim_{u\downarrow0}\nu=\frac D2\,\frac{H(a)}{4c/\ell}.
\]
The smallness requirement and decay constants may depend on the cycle.
\end{thm}

\begin{proof}
Let $\calL$ be the two-step derivative. In cell frequency $p=2k$ its matrix is conjugate to $K^2$ by the change of basis with columns $(1,\ee^{\ii k})^\top$ and $(1,-\ee^{\ii k})^\top$. Near $p=0$ it has a simple eigenvalue $\lambda(p)=1-\nu p^2+O(p^4)$ with analytic projection $\Pi(p)$. Indeed the roots of $K$ are simple there for fixed $u>0$, and its trace and determinant are even. If $\lambda_2$ denotes the other root of $K$ at zero, the identity for $\det(I-K)$ gives
\[
 \nu=\frac{[\partial_y(1-A)]_{y=0}\,J_0(0,u^2,a)}
 {2(1-\lambda_2)} .
\]
The factor $1/2$ accounts for squaring the eigenvalue and changing to cell units. Positivity follows from Lemma~\ref{det} and \eqref{coupling}. Since $1-\lambda_2=(4c/\ell)u^2+O(u^4)$, the limit follows.

After isolating the neutral branch near zero, the remaining matrix powers decay exponentially in $n$, uniformly in frequency. To see uniformity even at coincident eigenvalues, use the resolvent on a circle of radius below one enclosing the relevant spectrum on the compact frequency set. Near zero the neutral part is bounded by $C\exp(-c_0np^2)$ for some $c_0>0$. At $p=0$ its range is the span of $\mathbf e=(1,1)^\top$, killed by the difference operator.
\clearpage
Thus the symbol of $\nabla\Pi(p)$ is $O(|p|)$. Fourier inversion and Parseval's identity give
\begin{equation}\label{green}
 \|\calL^n g\|_\infty\le C(1+n)^{-1/2}\|g\|_1,\qquad
 \|\nabla\calL^n g\|_2\le C(1+n)^{-3/4}\|g\|_1.
\end{equation}
For fixed $g\in\ell^1$, write $G_r=(g_{2r},g_{2r+1})^\top$. With $\Pi(0)=\mathbf e\,b^\top$ and $b^\top\mathbf e=1$, the leading term of $\calL^n g$ in cells is the Gaussian in \eqref{gaussian} of mass $m(g)=b^\top\sum_r G_r$. In fact, after $p=\xi/\sqrt n$, the Fourier integrand with the oscillation removed converges in $L^1(\dd\xi)$ by the Gaussian bound and continuity of $\widehat G$ at zero. The resulting error is uniform in $r$.

\paragraph{The nonlinear estimate.}
Write $v(n+1)=\calL v(n)+\mathcal N(v(n))$. For small $\|v\|_\infty$,
\begin{equation}\label{nonlin}
 \|\mathcal N(v)\|_1\le C\|\nabla v\|_2^2 .
\end{equation}
For one step, the denominator in \eqref{lattice} is bounded below by a positive contribution from $m=1$. First derivatives of the quotient in the individual distances are bounded by $C\omega_m$ and second derivatives by
$C(\one_{m=l}\omega_m+\omega_m\omega_l)$ for $\omega_m=\exp(-c_1m^2)$ with sufficiently small $c_1>0$. This follows by differentiating the numerator and denominator on the bounded displacement ball. Taylor's formula and weighted Cauchy--Schwarz bound the one-step remainder at $j$ by
\[
 C\sum_m\omega_m |v_{j+m}-v_j|^2.
\]
Summing and using $\|v_{\cdot+m}-v\|_2\le |m|\,\|\nabla v\|_2$ gives the claim for one step. The difference between the one-step error and $v$ is bounded in $\ell^2$ by $C\|\nabla v\|_2$ by the first derivative estimate. Hence its new gradient is bounded by the same quantity up to a constant. The one-step linearization is bounded on $\ell^1$, so composing the two estimates proves \eqref{nonlin}.

\paragraph{Iteration.}
Set $g_j=\mathcal N(v(j))$. Duhamel's formula gives
\[
 v(n)=\calL^n v(0)+\sum_{j=0}^{n-1}\calL^{n-1-j}g_j .
\]
For $\alpha=1/2,3/4$ the sum of $(n-j)^{-\alpha}(1+j)^{-3/2}$ over $0\le j<n$ is $O((1+n)^{-\alpha})$ by splitting at $n/2$. Thus an inductive bound $M\eps$ for the two weighted norms in \eqref{decay} up to step $n-1$ yields $C\eps+C'M^2\eps^2$ at step $n$. Taking $M>2C$ and then $\eps$ small proves \eqref{decay} and keeps both phases in the displacement ball.
\clearpage
Now $\mathcal M=m(v(0))+\sum_{j\ge0}m(g_j)$ converges absolutely. Each fixed summand has the asserted Gaussian limit since any fixed time offset changes the profile by $o(n^{-1/2})$ uniformly. After multiplication by $\sqrt n$, the tail with $J\le j\le n/2$ is $O(\sum_{j\ge J}\|g_j\|_1)$ by \eqref{green}, and the part $j>n/2$ is $O(n^{-1/2})$. Letting $J$ increase proves \eqref{gaussian}.
\end{proof}

\section{Bounds and numerical checks}
\paragraph{Enclosures.}
Here are details to reproduce the signs used above without relying on floating-point optimization. For $\astar$ use endpoints $a_-=2.1636521743$ and $a_+=2.1636521744$. Evaluate $R$ at each endpoint, then evaluate \eqref{pq}, \eqref{eta}, \eqref{cubic}, \eqref{mom} and \eqref{coupling} with $a\in[a_-,a_+]$. The following intervals have been rounded outwards.
\begin{center}
\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{lrr@{\qquad}lrr}
\hline
Quantity&Lower&Upper&Quantity&Lower&Upper\\ \hline
$R(a_-)$&$0$&$10^{-10}$&$R(a_+)$&$-10^{-9}$&$0$\\
$P$&$0.88450$&$0.88451$&$Q$&$0.11950$&$0.11951$\\
$H$&$23.8492$&$23.8494$&$\eta$&$0.10856$&$0.10857$\\
$\eta-Q/P$&$-0.02654$&$-0.02653$&$P/(2\sqrt{QH})$&$0.26195$&$0.26198$\\ \hline
\end{tabular}
\end{center}
Each bound is strict. To check the table, retain $1\le m\le7$ in every unnormalized sum. The tails are bounded by $\sum_{m\ge8}100m^8\exp(-(m^2-1))<10^{-17}$, by the first term and a geometric ratio below $10^{-5}$. Use
\[
 R'=\sum_{m\ge1}(-1)^{m-1}m^2 v_m
 \left(-m^2-\frac{(1-am^2)(m^2-1)}{2}\right).
\]
For $x=a(m^2-1)/2$, bound $\exp(-x/64)$ by alternating Taylor sums through degrees 35 and 36, then raise the interval to power 64. All endpoints can be rounded out to multiples of $10^{-28}$ after each arithmetic operation. Compare the last entry after squaring. The interval computation is separate from the simulations below.

\paragraph{Checking the finite correction.}
Solving $L_h(\pi)=L_h(\pi-h)$ for the root $a_N$ near $\astar$ in the exact circle sums gives
\begin{center}
\small\renewcommand{\arraystretch}{1.15}
\begin{tabular}{rcc}
\hline
$N$&$a_N$&$(a_N-\astar)/h^2$\\ \hline
32&2.16227149281&$-0.03581242$\\
64&2.16337423533&$-0.02883697$\\
128&2.16358684855&$-0.02711094$\\
256&2.16363610209&$-0.02668062$\\
512&2.16364817244&$-0.02657312$\\ \hline
\end{tabular}
\end{center}
\noindent These are numerical roots. The asymptotic proof of mode selection does not require a claim about the minimum $N$ at which the formula applies.

\clearpage
\paragraph{Checking the two-cycle.}
For the right panel of Figure~1, we form the orbit by \eqref{branch}, apply the original Cartesian update twice, and compute the spectral radius $\rho$ of the product of the two full angular Jacobians after removing one eigenvalue closest to one. For $d=\theta_l-\theta_j$ put $V(d)=\exp(b(\cos d-1))(t-\exp(\ii d))$. An off-diagonal Jacobian entry is $\operatorname{Im}(V'(d)/\sum_{s\ne j}V(\theta_s-\theta_j))$. Set the diagonal by unit row sum. This method avoids the two-mode reduction. The left panel uses bisection on the derivative of the limiting response on the interior branch.
\begin{center}
\small\renewcommand{\arraystretch}{1.18}
\begin{tabular}{rrrcc}
\hline
$N$&$a$&$u$&$\gamma$&$\rho$\\ \hline
64&2.142&0.004&0.3232975139&1.00094003\\
64&2.142&0.009&0.3233183331&0.99819316\\
128&2.142&0.004&0.3226879609&1.00082600\\
128&2.142&0.009&0.3227088170&0.99818609\\
64&2.200&0.010&0.3172992369&0.99769564\\ \hline
\end{tabular}
\end{center}
In these five checks the maximum two-step return error in complex coordinates was below $10^{-12}$. At $a=2.142$ the direction of the stability change is the same at both sizes. These computations test the algebra, without establishing a global phase diagram.

\paragraph{A check in cell coordinates.}
As a separate test of the slope, differentiate \eqref{lattice} directly in the two coordinates of a cell, using the phase factor $\exp(2\ii k\lfloor m/2\rfloor)$ from an even source and reflection for the odd source. Form the product $T$ at the two signed amplitudes. With $\delta=\astar-a$, solve $\det(I-T)=0$ and $\partial_k\det(I-T)=0$ near $u=0.3\delta$, $k=1.9\sqrt{\delta}$. The resulting $u/\delta$ at $\delta=10^{-2},10^{-4},10^{-6}$ is $0.263734$, $0.261985$, $0.261967$ respectively. Increasing the offset cutoff from 12 to 16 changes these ratios by less than $10^{-16}$. At $\astar$, $u=10^{-5}$ and $k=10^{-10}$ the neutral eigenvalue gives $(1-\lambda)/(4k^2)\simeq1.073411$, consistent with Theorem~\ref{diffusion}.

\paragraph{Scope and provenance.}
OpenAI Codex selected the question, developed the arguments, drafted the manuscript and generated the verification programs. The derivations have not undergone independent human review. The model and the original dispersion formulas are due to \cite{GYC}. Priority for the results proposed here remains subject to further literature review.


\begingroup\small
\begin{thebibliography}{9}
\bibitem{GYC} Q. Gao, Z. Yang and X. Chen.
\emph{Nonequilibrium phases of repulsive self-attention: Chaos, attention condensation, and emergent locality}.
\href{https://arxiv.org/abs/2609.28448}{arXiv:2609.28448} (2026), especially eqs.~(58)--(66), (131)--(154) and Fig.~8.
\bibitem{GLPR} B. Geshkovski, C. Letrouit, Y. Polyanskiy and P. Rigollet.
\emph{A mathematical perspective on Transformers}.
\href{https://arxiv.org/abs/2312.10794}{arXiv:2312.10794} (2023).
\bibitem{GKPR} B. Geshkovski, H. Koubbi, Y. Polyanskiy and P. Rigollet.
\emph{Dynamic metastability in the self-attention model}.
\href{https://arxiv.org/abs/2410.06833}{arXiv:2410.06833} (2024).
\bibitem{DLMF} NIST Digital Library of Mathematical Functions.
\emph{Theta functions, infinite products and related results}.
\href{https://dlmf.nist.gov/20.5.E3}{Section~20.5(i), formula 20.5.3}.
\bibitem{JZ} M. Johnson and K. Zumbrun.
\emph{Nonlinear stability of spatially-periodic traveling-wave solutions of systems of reaction diffusion equations}.
\href{https://arxiv.org/abs/1004.0909}{arXiv:1004.0909} (2010).
\bibitem{SSSU} B. Sandstede, A. Scheel, G. Schneider and H. Uecker.
\emph{Diffusive mixing of periodic wave trains in reaction-diffusion systems}.
\href{https://arxiv.org/abs/1106.4342}{arXiv:1106.4342} (2011).
\end{thebibliography}
\endgroup
\end{document}